\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm,array,booktabs,alltt,tikz,xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A new upper bound for the reflexivity of point sets in general position},pdfauthor={Kish.}}
\definecolor{figfill}{RGB}{222,232,244}
\definecolor{figblue}{RGB}{30,90,170}
\definecolor{figred}{RGB}{190,40,40}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\refl}{\operatorname{refl}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\rhob}{\bar\rho}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\codeurl}{\url{https://github.com/kishworlds/reflex-polygonization}}
\newcommand{\figtwo}{%
\begin{tikzpicture}[line join=round,line cap=round,x=0.05cm,y=0.05cm]\fill[figfill] (4,10)--(100,6)--(54,92)--(82,10)--(55,27)--(20,21)--(36,26)--(49,45)--(53,67)--(39,63)--cycle;\draw[line width=0.7pt] (4,10)--(100,6)--(54,92)--(82,10)--(55,27)--(20,21)--(36,26)--(49,45)--(53,67)--(39,63)--cycle;\fill (4,10) circle[radius=1.5pt];\fill (100,6) circle[radius=1.5pt];\fill (54,92) circle[radius=1.5pt];\fill[figred] (20,21) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (20,21) circle[radius=3.8pt];\fill[figred] (82,10) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (82,10) circle[radius=3.8pt];\fill (53,67) circle[radius=1.5pt];\fill (55,27) circle[radius=1.5pt];\fill (39,63) circle[radius=1.5pt];\fill (49,45) circle[radius=1.5pt];\fill (36,26) circle[radius=1.5pt];\end{tikzpicture}\hspace{1.6cm}
\begin{tikzpicture}[line join=round,line cap=round,x=0.05cm,y=0.05cm]\fill[figfill] (4,10)--(100,6)--(82,10)--(55,27)--(54,92)--(53,67)--(49,45)--(36,26)--(20,21)--(39,63)--cycle;\draw[line width=0.7pt] (4,10)--(100,6)--(82,10)--(55,27)--(54,92)--(53,67)--(49,45)--(36,26)--(20,21)--(39,63)--cycle;\fill (4,10) circle[radius=1.5pt];\fill (100,6) circle[radius=1.5pt];\fill (54,92) circle[radius=1.5pt];\fill[figred] (20,21) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (20,21) circle[radius=3.8pt];\fill[figred] (82,10) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (82,10) circle[radius=3.8pt];\fill[figred] (53,67) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (53,67) circle[radius=3.8pt];\fill[figred] (55,27) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (55,27) circle[radius=3.8pt];\fill (39,63) circle[radius=1.5pt];\fill[figred] (49,45) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (49,45) circle[radius=3.8pt];\fill[figred] (36,26) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (36,26) circle[radius=3.8pt];\end{tikzpicture}
}
\newcommand{\figglue}{\begin{tikzpicture}[line join=round,line cap=round,x=0.062cm,y=0.062cm]\fill[figfill] (0,0)--(120,0)--(84,26)--(100,38)--(112,70)--(88,74)--(88,49)--(62,30)--(41,35)--(20,28)--(44,58)--(56,70)--(34,82)--(12,62)--cycle;
\draw[gray,line width=0.4pt] (59.6,-6)--(66.4,96);
\draw[figblue,densely dashed,line width=0.9pt] (0,0)--(62,30)--(120,0);
\draw[line width=0.7pt] (120,0)--(84,26)--(100,38)--(112,70)--(88,74)--(88,49)--(62,30)--(41,35)--(20,28)--(44,58)--(56,70)--(34,82)--(12,62)--(0,0);
\draw[figblue,line width=1.5pt] (0,0)--(120,0);\fill (0,0) circle[radius=1.5pt];\fill (120,0) circle[radius=1.5pt];\fill[figred] (62,30) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (62,30) circle[radius=3.8pt];\fill[figred] (84,26) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (84,26) circle[radius=3.8pt];\fill (100,38) circle[radius=1.5pt];\fill (112,70) circle[radius=1.5pt];\fill (88,74) circle[radius=1.5pt];\fill[figred] (88,49) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (88,49) circle[radius=3.8pt];\fill (41,35) circle[radius=1.5pt];\fill[figred] (20,28) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (20,28) circle[radius=3.8pt];\fill (12,62) circle[radius=1.5pt];\fill (34,82) circle[radius=1.5pt];\fill[figred] (44,58) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (44,58) circle[radius=3.8pt];\fill (56,70) circle[radius=1.5pt];
\node[below] at (0,-1) {$p$};\node[below] at (120,-1) {$q$};\node[left] at (61,37) {$t$};\node at (118,82) {$R$};\node at (10,84) {$L$};\end{tikzpicture}}
\newcommand{\figpicture}{\begin{tikzpicture}[line join=round,line cap=round,x=0.05cm,y=0.05cm]
\fill[black!7] (-5,106)--(-5,92)--(-5,92)--(30,92)--(30,74)--(50,74)--(50,50)--(73,50)--(73,26)--(93,26)--(93,-4)--(112,-4)--(112,106)--cycle;
\draw[gray,line width=0.4pt] (-5,92)--(-5,92)--(30,92)--(30,74)--(50,74)--(50,50)--(73,50)--(73,26)--(93,26)--(93,-4);
\fill (30,92) circle[radius=1.5pt];\node[above right=-1pt] at (30,92) {$t_1$};
\fill (12,81) circle[radius=1.5pt];
\fill (21,62) circle[radius=1.5pt];
\fill (50,74) circle[radius=1.5pt];\node[above right=-1pt] at (50,74) {$t_2$};
\fill (6,46) circle[radius=1.5pt];
\fill (45,42) circle[radius=1.5pt];
\fill (33,31) circle[radius=1.5pt];
\fill (17,20) circle[radius=1.5pt];
\fill (73,50) circle[radius=1.5pt];\node[above right=-1pt] at (73,50) {$t_3$};
\fill (62,36) circle[radius=1.5pt];
\fill (56,15) circle[radius=1.5pt];
\fill (93,26) circle[radius=1.5pt];\node[above right=-1pt] at (93,26) {$t_4$};
\fill (83,9) circle[radius=1.5pt];
\draw[->,gray] (105,-4)--(117,-4) node[right,black] {$p$};\draw[->,gray] (-5,98)--(-5,110) node[above,black] {$q$};\end{tikzpicture}\hspace{0.9cm}\begin{tikzpicture}[line join=round,line cap=round,x=0.05cm,y=0.05cm]
\fill[figfill] (-5,106)--(-5,-4)--(12.552,-4)--(65.3633,106)--(65.3633,106)--cycle;
\draw[figblue,line width=0.8pt] (12.552,-4)--(65.3633,106);
\draw[gray,densely dashed,line width=0.4pt] (50,106)--(50,-4);\draw[gray,densely dashed,line width=0.4pt] (-5,74)--(112,74);
\fill (30,92) circle[radius=1.5pt];
\fill (12,81) circle[radius=1.5pt];
\fill (21,62) circle[radius=1.5pt];
\fill (50,74) circle[radius=1.5pt];
\fill (6,46) circle[radius=1.5pt];
\fill (45,42) circle[radius=1.5pt];
\fill (33,31) circle[radius=1.5pt];
\fill (17,20) circle[radius=1.5pt];
\fill (73,50) circle[radius=1.5pt];
\fill (62,36) circle[radius=1.5pt];
\fill (56,15) circle[radius=1.5pt];
\fill (93,26) circle[radius=1.5pt];
\fill (83,9) circle[radius=1.5pt];
\node[below right=-1pt] at (50,74) {$t$};
\node[right=-1pt] at (30,92) {$x_{1}$};
\node[left=-1pt] at (12,81) {$x_{2}$};
\node[left=-1pt] at (21,62) {$x_{3}$};
\node[left=-1pt] at (6,46) {$x_{4}$};
\node[left=-1pt] at (17,20) {$x_{5}$};
\node[right=-1pt] at (33,31) {$x_{6}$};
\node[left=-1pt] at (45,42) {$x_{7}$};
\draw[->,gray] (105,-4)--(117,-4) node[right,black] {$p$};\draw[->,gray] (-5,98)--(-5,110) node[above,black] {$q$};\node at (10,100) {$R$};\node at (100,60) {$L$};\end{tikzpicture}}
\newcommand{\figcert}{\begin{tikzpicture}[line join=round,line cap=round,x=0.06cm,y=0.06cm]
\filldraw[fill=figfill,draw=black!45,line width=0.3pt] (120,0)--(126,46)--(0,0)--cycle;
\filldraw[fill=figfill,draw=black!45,line width=0.3pt] (126,46)--(96,40)--(0,0)--cycle;
\filldraw[fill=figfill,draw=black!45,line width=0.3pt] (96,40)--(84,82)--(70,50)--cycle;
\filldraw[fill=figfill,draw=black!45,line width=0.3pt] (96,40)--(70,50)--(0,0)--cycle;
\filldraw[fill=figfill,draw=black!45,line width=0.3pt] (70,50)--(44,56)--(38,30)--cycle;
\filldraw[fill=figfill,draw=black!45,line width=0.3pt] (44,56)--(16,66)--(38,30)--cycle;
\filldraw[fill=figfill,draw=black!45,line width=0.3pt] (70,50)--(38,30)--(0,0)--cycle;
\filldraw[fill=black!13,draw=black!45,line width=0.3pt] (126,46)--(96,40)--(84,82)--cycle;
\filldraw[fill=black!13,draw=black!45,line width=0.3pt] (84,82)--(70,50)--(16,66)--cycle;
\filldraw[fill=black!13,draw=black!45,line width=0.3pt] (70,50)--(44,56)--(16,66)--cycle;
\filldraw[fill=black!13,draw=black!45,line width=0.3pt] (16,66)--(38,30)--(0,0)--cycle;
\draw[densely dashed,line width=0.8pt] (120,0)--(126,46)--(84,82)--(16,66)--(0,0);
\draw[figblue,line width=1.3pt] (0,0)--(120,0);\draw[line width=1.1pt] (120,0)--(126,46)--(96,40)--(84,82)--(70,50)--(44,56)--(16,66)--(38,30)--(0,0);\fill (120,0) circle[radius=1.5pt];\fill (126,46) circle[radius=1.5pt];\fill[figred] (96,40) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (96,40) circle[radius=3.8pt];\fill (84,82) circle[radius=1.5pt];\fill[figred] (70,50) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (70,50) circle[radius=3.8pt];\fill[figred] (44,56) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (44,56) circle[radius=3.8pt];\fill (16,66) circle[radius=1.5pt];\fill[figred] (38,30) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (38,30) circle[radius=3.8pt];\fill (0,0) circle[radius=1.5pt];
\node[right] at (121,-1) {$q=h_0$};\node[left] at (-1,-1) {$t=h_4$};\node[right] at (127,46) {$h_1$};\node[above] at (84,83) {$h_2$};\node[above left] at (16,66) {$h_3$};\end{tikzpicture}}
\newcommand{\figfourteen}{\begin{tikzpicture}[line join=round,line cap=round,x=0.0078cm,y=0.0068cm]\fill[figfill] (616,860)--(0,14)--(345,88)--(244,154)--(379,196)--(315,290)--(456,412)--(551,132)--(630,79)--(719,125)--(771,50)--(831,183)--(877,41)--(1024,0)--cycle;\draw[line width=0.7pt] (616,860)--(0,14)--(345,88)--(244,154)--(379,196)--(315,290)--(456,412)--(551,132)--(630,79)--(719,125)--(771,50)--(831,183)--(877,41)--(1024,0)--cycle;\draw[figblue,line width=1.7pt] (616,860)--(0,14);\fill (616,860) circle[radius=1.5pt];\fill (0,14) circle[radius=1.5pt];\fill[figred] (315,290) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (315,290) circle[radius=3.8pt];\fill[figred] (244,154) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (244,154) circle[radius=3.8pt];\fill[figred] (456,412) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (456,412) circle[radius=3.8pt];\fill (379,196) circle[radius=1.5pt];\fill (345,88) circle[radius=1.5pt];\fill (551,132) circle[radius=1.5pt];\fill (630,79) circle[radius=1.5pt];\fill[figred] (719,125) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (719,125) circle[radius=3.8pt];\fill (771,50) circle[radius=1.5pt];\fill[figred] (831,183) circle[radius=2.1pt];\draw[figred,line width=0.6pt] (831,183) circle[radius=3.8pt];\fill (877,41) circle[radius=1.5pt];\fill (1024,0) circle[radius=1.5pt];
\node[above] at (616,866) {$a$};\node[left] at (-8,10) {$b$};\end{tikzpicture}}

\title[Reflexivity of point sets in general position]{A new upper bound for the reflexivity\\ of point sets in general position}
\author{Kish.}
\address{Independent. ORCID: \href{https://orcid.org/0009-0000-6582-2054}{0009-0000-6582-2054}}
\date{January 5, 2027}
\subjclass[2020]{Primary 68U05; Secondary 52C45, 68V15}
\keywords{polygonization, simple polygon, reflex vertex, reflexivity, order type, satisfiability, formal proof}

\begin{document}
\begin{abstract}
Let $S$ be a set of $n\ge3$ points in the plane, no three of them on a line. We show that there is a simple polygon with vertex set $S$ that has at most $(2n-1)/5$ reflex vertices. In the usual notation, $\rho(n)\le(2n-1)/5$ for point sets in general position; the best earlier bound we know of is $5n/12+O(1)$, by Ackerman, Aichholzer and Keszegh (2009). The lower bound $\lfloor n/4\rfloor$ of Arkin et al.\ is not changed, so that a gap between $n/4$ and $2n/5$ remains. The proof cuts off a block of points whose size depends on the set. That a suitable block always exists is reduced to a finite statement about sign vectors of at most $19$ points, which is proved by computer. The whole proof, with the finite part, is formalized in Lean~4. We also give sets of $14$ and of $15$ points with a prescribed hull edge for which every polygonization through this edge has at least $5$ reflex vertices. This part is a computer enumeration and is not formalized. It shows that the earlier method cannot improve the factor $5/12$ by way of blocks of at most $15$ points.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A \emph{polygonization} of a finite set $S$ of points in the plane is a simple polygon whose vertex set is $S$. A vertex of a simple polygon is \emph{reflex} if the interior angle there is larger than $\pi$. Write $\refl(P)$ for the number of reflex vertices of $P$. The \emph{reflexivity} $\rho(S)$ is the smallest value of $\refl(P)$ over all polygonizations $P$ of $S$; it measures how far $S$ is from being in convex position (Figure~\ref{fig:problem}). Let $\rho(n)$ be the largest value of $\rho(S)$ over all sets $S$ of $n$ points \emph{in general position}, that is, with no three points on a line.

\begin{figure}[!ht]
\centering\figtwo
\caption{The same ten points with two polygonizations. The left one has $2$ reflex vertices (circled), the smallest possible number for this set; the right one has $6$.}\label{fig:problem}
\end{figure}

\begin{theorem}\label{thm:main}
Let $n\ge3$ and let $S$ be a set of $n$ points in the plane, no three of them on a line. Then $S$ has a polygonization with at most $(2n-1)/5$ reflex vertices. In other words,
\[
\rho(n)\le\frac{2n-1}5\qquad(n\ge3).
\]
\end{theorem}

The notion was introduced by Arkin et al.~\cite{Arkin}, who proved $\lfloor n/4\rfloor\le\rho(n)\le\lceil n/2\rceil$ and conjectured $\rho(n)=\lfloor n/4\rfloor$. This fails already for $n=6$, since $\rho(6)=2$. Ackerman, Aichholzer and Keszegh~\cite{AAK} replaced the conjecture by $\lfloor n/4\rfloor\le\rho(n)\le\lceil n/4\rceil$ and proved $\rho(n)\le5\lfloor(n-2)/12\rfloor+4$. The question for the exact value is Problem~66 of The Open Problems Project~\cite{TOPP}. The paper~\cite{Arkin} and the page~\cite{TOPP} do not state the condition that no three points are on a line; \cite{AAK} assumes it throughout. We need it, and Theorem~\ref{thm:main} says nothing about sets with three points on a line.

Theorem~\ref{thm:main} does not determine $\rho(n)$, not even asymptotically: for large $n$ we only know that $\rho(n)/n$ is between $1/4-o(1)$ and $2/5$.

The proof is an induction in which one side of the polygon is prescribed. For an edge $pq$ of the convex hull of $S$ let $\rho_{pq}(S)$ be the smallest number of reflex vertices of a polygonization of $S$ that has $pq$ as a side, and let $\rhob(n)$ be the largest value of $\rho_{pq}(S)$ over all sets $S$ of $n$ points in general position and all hull edges $pq$. Clearly $\rho(n)\le\rhob(n)$. What we prove is $\rhob(n)\le(2n-1)/5$ for $n\ge2$ (Theorem~\ref{thm:bar}).

The method of~\cite{AAK} turns a bound $\rhob(k)\le l$, if also $\rhob(k')\le l$ for all $k'\le k$, into $\rho(n)\le\frac{l+1}{k-1}n+l$ \cite[Corollary~4.1]{AAK}. The factor $5/12$ is the case $k=13$, $l=4$. The next cases that would improve the factor $5/12$ are $k=14$ and $k=15$ with $l=4$; they would give $5/13$ and $5/14$. Table~2 of~\cite{AAK} leaves open whether $\rhob(14)$ and $\rhob(15)$ are $4$ or $5$. They are $5$, so these cases do not occur:

\begin{theorem}\label{thm:fourteen}
$\rhob(14)=\rhob(15)=5$.
\end{theorem}

The new part is the lower bounds. They come from explicit sets, whose polygonizations were enumerated by computer (Section~\ref{sec:fourteen}); they are not part of the formalization. For Theorem~\ref{thm:main} we therefore do not fix the size of the block that is cut off.

\subsection*{Comparison with the earlier bounds}
We have $(2n-1)/5<5n/12$ for all $n$. For small $n$ the results of~\cite{AAK} are better: their table gives $\rho(n)=0,1,1,2,2,2,3,3,3$ for $n=3,\dots,11$ and $\rhob(11)=\rhob(12)=\rhob(13)=4$, whereas $\lfloor(2\cdot13-1)/5\rfloor=5$. The number $\lfloor(2n-1)/5\rfloor$ is smaller than $5\lfloor(n-2)/12\rfloor+4$ for all $n\ge74$, and for $3\le n\le73$ it is larger only for $n=13$.

\subsection*{Related work}
Seamons~\cite{Seamons} gives $12$ points with integer coordinates and reflexivity $4$, so that $\rho(12)=4$; this contradicts the conjecture of~\cite{AAK} for $n=12$. Four projects of the group \emph{lean4human} treat the same problem. Two of them contain formal proofs of known facts: the bounds $\lfloor n/4\rfloor\le\rho(n)\le\lceil n/2\rceil$ of~\cite{Arkin} are proved in~\cite{LH5}, and \cite{LH6} shows with six points that the equality $\rho(n)=\lfloor n/4\rfloor$ does not hold for all $n$. The third~\cite{LH4} has a formal proof of an exact formula for $\rho(n)$, $n\ge3$, as a sum of weights of closed walks over placements of points in a grid; we have found no numerical bound derived from it there. The fourth~\cite{LH7} aims at a formal proof of the bound $5n/12+O(1)$ of~\cite{AAK}. A comment in its discussion~\cite{LHcomment} contains a written proof, with a conditional reduction checked in Lean, that a bound for $13$ points with a prescribed hull edge is sufficient. On January~4, 2027 the computational part for $11$ and $13$ points was still listed there as open. We use this comment; see below.

\subsection*{Outline}
Section~\ref{sec:prelim} fixes the notation and a projective picture in which $p$ and $q$ are at infinity. Section~\ref{sec:glue} shows how a polygonization of a block is joined to one of the remaining points, and Section~\ref{sec:induction} derives Theorem~\ref{thm:main} from the existence of a \emph{good block} in every set of at least $20$ points. Section~\ref{sec:exist} reduces this existence to finitely many cases, Section~\ref{sec:finite} states them as satisfiability problems, and Section~\ref{sec:comp} reports the computation and its checks. Section~\ref{sec:fourteen} proves Theorem~\ref{thm:fourteen}. Section~\ref{sec:lean} describes the formalization and the places where it differs from the text.

\subsection*{How this proof was found}
The starting points were the cut of~\cite[Lemma~3]{AAK}, their observation that only $36$ order types of $11$ points are hard, and the comment~\cite{LHcomment}, from which we took the two coordinates of Section~\ref{sec:prelim} and the way to choose the point $t$ and the cutting line. The new parts are that the size of the block varies, that the block may also be taken from a sweep over the points behind $t$, and the finite statement to which this leads. The construction, the proofs, the programs, the Lean code and most of the text were produced by the AI system Claude (Anthropic), working under the author's direction. No human mathematician has checked the proofs so far.

\section{Notation and the picture}\label{sec:prelim}

All point sets are finite and in general position. For points $a,b,c$ let $[a,b,c]$ be twice the signed area of the triangle $abc$; it is positive if $a,b,c$ is a left turn. A \emph{hull edge} of $S$ is an ordered pair $pq$ of points of $S$ with $[p,q,x]>0$ for all other $x\in S$, so that $S$ lies to the left of $p\to q$. If $|S|=2$, then the segment $pq$ counts as a polygonization of $S$ without reflex vertices; thus $\rhob(2)=0$. We use the symbols $\rho_{pq}(S)$ and $\rhob(n)$ of the introduction for $|S|,n\ge2$. If there were no polygonization with the side $pq$, we would put $\rho_{pq}(S)=\infty$; Corollary~\ref{cor:cut} shows that this does not happen.

Let $pq$ be a hull edge of $S$ and $S^\circ=S\setminus\{p,q\}$. Choose affine coordinates with $p=(0,0)$, $q=(1,0)$ and $y>0$ on $S^\circ$. The map
\begin{equation}\label{eq:phi}
\Phi(x,y)=\Bigl(\frac{1-x}y,\ \frac xy\Bigr)\qquad(y>0)
\end{equation}
is the restriction of a projective map and preserves the orientation of triples. It sends $p$ to the point at infinity in the direction to the right and $q$ to the point at infinity in the direction upwards: lines through $p$ become horizontal and lines through $q$ become vertical. Up to sign and scaling these are the coordinates used in~\cite{LHcomment}; a later comment in the same discussion~\cite{LHcommentB} notes that they come from a projective map which preserves orientations. In what follows, \emph{left, right, above, below} for points of $S^\circ$ refer to this picture. For $t,x\in S^\circ$,
\begin{equation}\label{eq:signs}
x\text{ is below }t\iff[p,t,x]>0,\qquad x\text{ is left of }t\iff[t,q,x]>0 .
\end{equation}
By general position no two points of $S^\circ$ are on a horizontal or on a vertical line. The lines that meet the open segment $pq$ become the lines of positive slope; $q$ is on their upper left side and $p$ on their lower right side.

A point $t\in S^\circ$ is a \emph{corner} if no point of $S^\circ$ is both above and right of $t$. Let $t_1,\dots,t_r$ be the corners from left to right. Then $t_1$ is the highest point, $t_{i+1}$ is the highest of the points right of $t_i$, and $t_r$ is the rightmost point (Figure~\ref{fig:picture}, left).

For a corner $t$ let $A(t)$ be the set of points of $S^\circ$ left of $t$. All points above $t$ are in $A(t)$. Turn the upward ray from $t$ counterclockwise by $\pi$ and list the points of $A(t)$ in the order in which the ray meets them:
\begin{equation}\label{eq:order}
x_1,x_2,\dots,x_a,\qquad a=|A(t)|;\qquad [t,x_i,x_j]>0\ \text{ for } i<j .
\end{equation}
The points above $t$ come first. We call this the \emph{rotation order} at $t$.

\begin{figure}[!ht]
\centering\figpicture
\caption{The picture: $p$ is at infinity to the right, $q$ at infinity upwards. Left: the corners; there is no point in the gray region. Right: the rotation order at a corner $t$ and the straight block $R=\{q,t,x_1,\dots,x_5\}$; the cutting line has positive slope.}\label{fig:picture}
\end{figure}

\section{Gluing}\label{sec:glue}

\begin{lemma}\label{lem:glue}
Let $pq$ be a hull edge of $S$ and $S=R\cup L$ with $R\cap L=\{t\}$, $t\ne p,q$, $q\in R$ and $p\in L$. Suppose
\begin{enumerate}
\item[(i)] $[t,q,x]>0$ for all $x\in R\setminus\{q,t\}$;
\item[(ii)] $[p,t,x]>0$ for all $x\in L\setminus\{p,t\}$;
\item[(iii)] $P$ is a polygonization of $R$ with the side $tq$, and the path $\pi$ from $q$ to $t$ that is left when this side is removed from $P$ meets $\conv L$ only in $t$.
\end{enumerate}
Then $\rho_{pq}(S)\le\refl(P)+1+\rho_{pt}(L)$.
\end{lemma}

If $|R|=2$, then $P$ and $\pi$ are the segment $tq$.

\begin{figure}[!ht]
\centering\figglue
\caption{Gluing. The sides $tq$ and $pt$ (dashed) of the two polygons are replaced by $pq$. Here both parts have $2$ reflex vertices and the new polygon has $5$.}\label{fig:glue}
\end{figure}

\begin{proof}
By (i) and (ii), $tq$ is a hull edge of $R$ and $pt$ is a hull edge of $L$. Let $Q$ be a polygonization of $L$ with the side $pt$ and $\rho_{pt}(L)$ reflex vertices, and let $\sigma$ be the path from $t$ to $p$ that is left when this side is removed. Consider the closed polygon $C$ that consists of the segment $pq$, the path $\pi$ and the path $\sigma$. Every point of $S$ is a vertex of $C$ exactly once.

\emph{$C$ is simple.} The paths $\pi$ and $\sigma$ are simple. Since $\sigma\subset\conv L$, they meet only in $t$ by (iii). Since $pq$ is a hull edge of $S$ and $S$ is in general position, $\pi$ meets the segment $pq$ only in $q$ and $\sigma$ meets it only in $p$.

\emph{The interior of $C$.} Let $\Delta$ be the closed triangle $pqt$, and let $P$ and $Q$ also denote the closed regions bounded by these polygons. We have $[p,q,t]>0$, so $\Delta$ is on the right of $t\to q$ and on the right of $p\to t$. By (i), $P$ is on the left of $t\to q$, and by (ii), $Q$ is on the left of $p\to t$. Hence $\Delta\cap P$ is the segment $tq$ and $\Delta\cap Q$ is the segment $pt$. Further, $P\cap Q=\{t\}$: the segment $tq$ without $t$ is strictly on the right of $p\to t$, so the boundary of $P$ meets $\conv L$ only in $t$. As $t$ is a vertex of $\conv L$, the set $\conv L\setminus\{t\}$ is connected, and so it is either inside or outside $P$. It contains $p$, which is not in $P$. So it is outside. Therefore $P\cup\Delta\cup Q$ arises from three disks (or segments, if $|R|=2$ or $|L|=2$) by gluing along full sides, and its boundary is $C$. So it is the region bounded by $C$.

\emph{Reflex vertices.} The vertices $p$ and $q$ of $C$ are vertices of the convex hull of $S$ and not reflex. At the points of $R\setminus\{q,t\}$ the interior angle of $C$ is the one of $P$, and at the points of $L\setminus\{p,t\}$ it is the one of $Q$. Only $t$ may be a new reflex vertex.
\end{proof}

Condition (iii) is about the polygon $P$ itself. It is in general not possible to replace $P$ by another polygonization of $R$ with the same side.

\subsection*{Straight blocks}
Let $t$ be a corner, let $h$ be the number of points above $t$, and let $x_1,\dots,x_a$ be as in~\eqref{eq:order}. For $h+2\le k\le a+2$ put
\[
R_k(t)=\{q,t,x_1,\dots,x_{k-2}\},\qquad L_k(t)=(S\setminus R_k(t))\cup\{t\}.
\]
We call $R_k(t)$ a \emph{straight block}.

\begin{lemma}\label{lem:straight}
For a straight block $R=R_k(t)$ and $L=L_k(t)$ the conditions (i) and (ii) of Lemma~\ref{lem:glue} hold, and (iii) holds for every polygonization $P$ of $R$ with the side $tq$. Hence
\[
\rho_{pq}(S)\le\rho_{tq}(R_k(t))+1+\rho_{pt}(L_k(t)).
\]
\end{lemma}

\begin{proof}
The points $x_i$ are left of $t$, which is (i). All points above $t$ are in $R$, so the points of $L\setminus\{p,t\}$ are below $t$, which is (ii). There is a line of positive slope through $t$ with $x_1,\dots,x_{k-2}$ strictly on the upper left side and all other points of $S^\circ\setminus\{t\}$ strictly on the lower right side: if $k-2<a$, take a line through $t$ whose lower half is between the rays to $x_{k-2}$ and $x_{k-1}$ (nearly horizontal if $k-2=h$); if $k-2=a$, take a nearly vertical line. The points above and left of $t$ are on the upper left side of every such line, and the points right of $t$, which are below $t$, are on the lower right side. This line separates $R$ from $L$ except for the common point $t$, so $\conv R\cap\conv L=\{t\}$.
\end{proof}

The following is \cite[Observation~4.2]{AAK} (there for $k>2$), which is derived there from Lemma~3, a statement on the existence of $t$, $R$ and $L$.

\begin{corollary}\label{cor:cut}
For $2\le k<n$ we have $\rhob(n)\le\rhob(k)+1+\rhob(n-k+1)$. In particular $\rhob(n)\le\lfloor(n-2)/2\rfloor$ for $n\ge2$.
\end{corollary}

\begin{proof}
Let $|S|=n$ and let $pq$ be a hull edge. Let $t=t_i$ be the first corner with $|A(t_i)|\ge k-2$; it exists because $|A(t_r)|=n-3$. If $i=1$, no point is above $t$. If $i>1$, no point right of $t_{i-1}$ is above $t_i$, so the points above $t_i$ are in $A(t_{i-1})\cup\{t_{i-1}\}$, and there are at most $k-2$ of them. Thus $R_k(t)$ is a straight block, and Lemma~\ref{lem:straight} gives the first claim, since $|L_k(t)|=n-k+1$. The second claim follows by induction with $k=3$ from $\rhob(2)=\rhob(3)=0$.
\end{proof}

\section{Good blocks and the induction}\label{sec:induction}

For $k\ge4$ put
\begin{equation}\label{eq:c}
c(k)=\Bigl\lfloor\frac{2(k-1)}5\Bigr\rfloor-1:\qquad
\begin{array}{c|ccccccccccccc}
k&4&5&6&7&8&9&10&11&12&13&14&15&16\\\hline
c(k)&0&0&1&1&1&2&2&3&3&3&4&4&5
\end{array}
\end{equation}
and $c(17)=c(18)=5$; larger blocks are not used.

\begin{definition}
Let $pq$ be a hull edge of $S$. A \emph{good block} of $(S,pq)$ consists of $R,L,t,P$ as in Lemma~\ref{lem:glue} with $k=|R|\ge4$ and $\refl(P)\le c(k)$.
\end{definition}

If there is a good block with $k$ points, then $|L|=n-k+1$ and Lemma~\ref{lem:glue} gives
\begin{equation}\label{eq:step}
\rho_{pq}(S)\le\Bigl\lfloor\frac{2(k-1)}5\Bigr\rfloor+\rhob(n-k+1).
\end{equation}

\begin{proposition}\label{prop:small}
$\rhob(8)\le2$, and $\rhob(m)\le(2m-1)/5$ for $2\le m\le19$.
\end{proposition}

\begin{proof}
The first part is \cite[Lemma~4]{AAK}. That proof uses a computation as well; we have repeated the statement by our own means (Section~\ref{sec:comp}). Corollary~\ref{cor:cut} gives $\rhob(m)\le0,0,1,1,2,2$ for $m=2,\dots,7$, and with $k=8$ it gives $\rhob(m)\le\rhob(m-7)+3$ for $m\ge9$. So for $m=2,\dots,19$ we obtain the bounds
\[
0,0,1,1,2,2,2,3,3,4,4,5,5,5,6,6,7,7,
\]
and none of them is larger than $(2m-1)/5$.
\end{proof}

Equality with $(2m-1)/5$ occurs in this list for $m=13$ and $m=18$.

\begin{theorem}\label{thm:good}
If $|S|\ge20$, then $(S,pq)$ has a good block for every hull edge $pq$ of $S$.
\end{theorem}

The proof occupies Sections~\ref{sec:exist} and~\ref{sec:finite}.

\begin{theorem}\label{thm:bar}
$\rhob(n)\le(2n-1)/5$ for all $n\ge2$.
\end{theorem}

\begin{proof}
For $n\le19$ this is Proposition~\ref{prop:small}. Let $n\ge20$ and assume the claim for all smaller numbers. By Theorem~\ref{thm:good} there is a good block for every $S$ and $pq$, and \eqref{eq:step} gives
\[
5\rho_{pq}(S)\le2(k-1)+2(n-k+1)-1=2n-1.\qedhere
\]
\end{proof}

Since every set of at least three points in general position has a hull edge, Theorem~\ref{thm:main} follows.

\section{Existence of good blocks: reduction to finitely many cases}\label{sec:exist}

Let $n=|S|\ge20$ and let $pq$ be a hull edge. Let $t=t_i$ be the first corner with $|A(t_i)|\ge9$; it exists since $|A(t_r)|=n-3$. Put $a=|A(t)|$. As in the proof of Corollary~\ref{cor:cut}, at most $9$ points are above $t$. Hence $R_k=R_k(t)$ is a straight block for $11\le k\le a+2$, and $x_{10},x_{11},\dots,x_a$ are below $t$ and left of it.

\subsection{Hard sets of eleven points}
We describe $R_k$ by its \emph{sign vector}: the signs of all triples of the sequence $t,q,x_1,\dots,x_{k-2}$. By Lemma~\ref{lem:straight}, $R_{11}$ gives a good block if $\rho_{tq}(R_{11})\le c(11)=3$. The following statement is proved by computer.
\begin{itemize}
\item[(H)] There is a list $\mathcal H$ of $72$ sign vectors such that $\rho_{tq}(R_{11})\le3$ or the sign vector of $R_{11}$ is in $\mathcal H$.
\end{itemize}
The list is closed under reflection, which exchanges $t$ and $q$. The $72$ vectors are $36$ pairs of mirror images, in agreement with the $36$ order types of~\cite[Section~4]{AAK}. In each of them the convex hull is a triangle. The proof does not use these remarks, and it does not use that the vectors in $\mathcal H$ are realized by points.

From now on the sign vector of $R_{11}$ is in $\mathcal H$. We distinguish two cases by the size of $a$.

\subsection{Case I: \texorpdfstring{$a\ge14$}{a >= 14}}
Here $R_{11},\dots,R_{16}$ are straight blocks. The two statements are
\begin{itemize}
\item[(E)] There is a list $\mathcal B$ of $192$ sign vectors on $14$ points such that, if $R_{11}$ is in $\mathcal H$ and $a\ge12$, then $\rho_{tq}(R_k)\le c(k)$ for some $k\in\{12,13,14\}$ or the sign vector of $R_{14}$ is in $\mathcal B$.
\item[(F)] If the sign vector of $R_{14}$ is in $\mathcal B$ and $a\ge14$, then $\rho_{tq}(R_k)\le c(k)$ for $k=15$ or $k=16$.
\end{itemize}
They give a good block in Case~I. The vectors in $\mathcal B$ are distributed unevenly: of the $72$ vectors in $\mathcal H$, $36$ have no extension in $\mathcal B$, and the numbers of extensions of the others are $2$, $3$ and $11$, each for $12$ vectors.

\subsection{Case II: \texorpdfstring{$9\le a\le13$}{9 <= a <= 13}}
Now the straight blocks at $t$ may not be sufficient, and we need points that are not left of $t$. Let
\[
C=S^\circ\setminus(A(t)\cup\{t\}).
\]
All points of $C$ are right of $t$ and below $t$, and $|C|=n-3-a\ge4$.

We go through $C$ in a certain order $v_1,v_2,\dots$ and record a word of zeros and ones. At each time there is a \emph{current corner} $\tau$, and the points taken since $\tau$ are the \emph{rotated points} of $\tau$; the other corners that were current before, and $t$, are \emph{finished}. The point $v_1$ is the highest point of $C$; it is the first current corner, and the first letter is $1$. Afterwards,
\begin{itemize}
\item if there are remaining points left of $\tau$, the next point is the first of them in the rotation order at $\tau$, and the letter is $0$;
\item otherwise $\tau$ becomes finished, the next point is the highest remaining point, it is the new current corner, and the letter is $1$.
\end{itemize}
In the situation after some steps, let $T$ be the set of \emph{seen} points: $q$, $t$, the points of $A(t)$, and the points $v_j$ taken so far. Let $U$ be the set of the remaining points of $C$.

\begin{lemma}\label{lem:unseen}
Let $\tau$ be the current corner and $z\in U$. Then
\begin{enumerate}
\item[(a)] $z$ is right of and below every finished corner, and below $\tau$;
\item[(b)] if $z$ is left of $\tau$, then $[\tau,y,z]>0$ for every rotated point $y$ of $\tau$.
\end{enumerate}
All points of $T\setminus\{q,\tau\}$ are left of $\tau$, and those that are not rotated points of $\tau$ are not right of the last finished corner.
\end{lemma}

\begin{proof}
A current corner is the highest of the points that remain at its time, so later points are below it. When it becomes finished, no remaining point is left of it. This is (a); for $t$ it is the definition of $C$. Statement (b) is the definition of the rotation order. A new corner is right of all finished corners by (a), and the other points seen before it are finished corners or left of one. A rotated point of $\tau$ is left of $\tau$ by definition.
\end{proof}

We look for a good block with $R\subseteq T$ that is valid whatever the set $U$ is. Let $\tau^*\in T\setminus\{q\}$ be a corner of $S$ with $[\tau^*,q,x]>0$ for $x\in R\setminus\{q,\tau^*\}$, and let $R\subseteq T$ with $q,\tau^*\in R$. We put
\[
L=(T\setminus R)\cup U\cup\{p,\tau^*\}.
\]
The point $\tau^*$ is $\tau$, a finished corner, or a corner in $A(t)$. In all cases every $z\in U$ is below $\tau^*$; if $\tau^*\ne\tau$, then $z$ is also right of $\tau^*$. Therefore (i) and (ii) of Lemma~\ref{lem:glue} follow from signs of triples of $T\cup\{p\}$. The next lemma does the same for (iii).

\begin{lemma}\label{lem:sep}
Let $T$, $U$, $R$, $L$ and $\tau^*$ be as above, let $\pi$ be a path from $q$ to $\tau^*$ with vertex set $R$, and let $[\tau^*,q,x]>0$ for $x\in R\setminus\{q,\tau^*\}$. Assume that all points of $L\setminus\{p,\tau^*\}$ are below $\tau^*$, and that every side $e$ of $\pi$ satisfies one of the following conditions. Here $q$ counts as a point that is above every point and lies on every vertical line.
\begin{enumerate}
\item[(h)] No end of $e$ is below $\tau^*$.
\item[(v)] There is a point $\sigma\in T\setminus\{q\}$, which is a finished corner or left of one, such that no end of $e$ is right of $\sigma$ and no point of $(T\setminus R)\cup\{\tau^*\}$ is left of $\sigma$.
\item[(s)] There is a point $r\in R$ below and left of $\tau^*$ such that no end of $e$ is strictly on the lower right side of the line $\tau^*r$ and no point of $T\setminus R$ is strictly on its upper left side. Moreover, if $\tau^*=\tau$, then $r$ is a rotated point of $\tau$, or $[\tau,r,y]>0$ for a rotated point $y$ of $\tau$.
\end{enumerate}
Then $\pi\cap\conv L=\{\tau^*\}$.
\end{lemma}

\begin{proof}
In each case there is a line $\ell$ with $e$ on one closed side and $L$ on the other, and we have to see that $e\cap\conv L\cap\ell\subseteq\{\tau^*\}$. We return to the original plane, where $p$ and $q$ are ordinary points.

(h) Let $\ell$ be the line $p\tau^*$. All points of $L\setminus\{p,\tau^*\}$ are strictly on one side of it, and $e$ is on the other closed side. By general position at most one end of $e$ is on $\ell$, and this can only be $\tau^*$. So $e\cap\ell\subseteq\{\tau^*\}$.

(v) Let $\ell$ be the line $q\sigma$. The points of $U$ are right of $\sigma$ by Lemma~\ref{lem:unseen}(a), and so is $p$. So $L$ is on the closed right side of $\ell$, and the only point of $L$ on $\ell$ can be $\sigma$. Hence $\conv L\cap\ell$ is empty, or it is $\{\sigma\}$ and $\sigma\in L$. If in the second case $\sigma$ is on $e$, it is an end of $e$ by general position, so it is in $R\cap L=\{\tau^*\}$.

(s) Let $\ell$ be the line $\tau^*r$. It has positive slope, so $p$ is strictly on the lower right side. Let $z\in U$. If $z$ is right of $\tau^*$, it is also below $\tau^*$ and therefore strictly on the lower right side. If $z$ is left of $\tau^*$, then $\tau^*=\tau$. In the rotation order at $\tau$, the point $r$ is a rotated point or comes before the rotated point $y$, and $z$ comes after all rotated points by Lemma~\ref{lem:unseen}(b). So $[\tau,r,z]>0$, which means that $z$ is strictly on the lower right side. By assumption and general position the points of $T\setminus R$ are there, too. So $\conv L\cap\ell=\{\tau^*\}$.
\end{proof}

For a straight block a single line $\ell$ serves all sides, by Lemma~\ref{lem:straight}. Lemma~\ref{lem:sep} is needed when this is not so, in particular for $R=T$, $\tau^*=\tau$, where the block consists of all points seen so far.

The statements for Case~II are as follows. A \emph{complete set of words} is a finite set of words that begin with $1$ such that every infinite sequence of zeros and ones that begins with $1$ has exactly one initial segment in the set.
\begin{itemize}
\item[(W)] Let $a\in\{9,10,11\}$ and let $R_{11}$ be in $\mathcal H$. There is a complete set of words, depending on $a$ and on the sign vector of $R_{11}$, such that, as soon as the sweep has produced one of these words, there are $\tau^*$, $R\subseteq T$ and a polygonization $P$ of $R$ with the side $\tau^*q$ and $\refl(P)\le c(|R|)$ that satisfy the conditions above.
\item[(X)] The same for $a\in\{12,13\}$, if the sign vector of $R_{14}$ is in $\mathcal B$; the set of words depends on $a$ and on the sign vector of $R_{14}$.
\end{itemize}
In all cases the words have length at most $4$. Since $|C|\ge4$, the sweep arrives at one of the words, and we obtain a good block. If $a\in\{12,13\}$ and $R_{14}$ is not in $\mathcal B$, then (E) gives a good block. So Theorem~\ref{thm:good} follows from (H), (E), (F), (W) and~(X).

\section{The finite statements}\label{sec:finite}

The statements (H), (E), (F), (W), (X) and $\rhob(8)\le2$ are about the signs of the triples of at most $19$ points: those of $T\cup\{p\}$ in (W) and (X), and those of $R_k$ in the others. They are proved in the following form.

\subsection{Admissible sign vectors}
A \emph{sign vector} on a finite set of labels is an alternating function $\chi$ from the triples of distinct labels to $\{1,-1\}$. Points in general position give the sign vector $\chi(a,b,c)=\operatorname{sign}[a,b,c]$. From
\begin{gather*}
[b,c,d]-[a,c,d]+[a,b,d]-[a,b,c]=0,\\
[z,a,b][z,c,d]-[z,a,c][z,b,d]+[z,a,d][z,b,c]=0
\end{gather*}
it follows that the signs $\chi(b,c,d)$, $-\chi(a,c,d)$, $\chi(a,b,d)$, $-\chi(a,b,c)$ are not all equal, and that the products $\chi(z,a,b)\chi(z,c,d)$, $-\chi(z,a,c)\chi(z,b,d)$, $\chi(z,a,d)\chi(z,b,c)$ are not all equal. We call $\chi$ \emph{admissible} if this holds for any four and any five distinct labels. Of the $2^{10}$ sign vectors on five labels $264$ are admissible. Thus the condition is that the restriction to any five labels is one of these $264$ vectors. Not every admissible vector comes from points. We prove the finite statements for all admissible vectors, which is more than is needed.

\subsection{Certificates for paths}\label{sec:cert}
Let $R$ have $k\ge3$ points and the hull edge $tq$. The following data show by signs of triples alone that a given closed polygon is simple, and they bound the number of its reflex vertices. Let $w_0=q,w_1,\dots,w_{k-1}=t$ be a list of the points of $R$. A \emph{triangulation} of an index interval $[i,j]$ is a triangulation of a convex polygon with the vertices $i,i+1,\dots,j$; it has $j-i-1$ triangles. A \emph{certificate} consists of (Figure~\ref{fig:cert})
\begin{enumerate}
\item[(1)] a \emph{frame} $0=i_0<i_1<\dots<i_m=k-1$, $m\ge2$, such that with $h_j=w_{i_j}$ we have $[h_0,h_j,h_{j+1}]>0$ for $1\le j<m$; or, instead, $[h_m,h_j,h_{j+1}]>0$ for $0\le j<m-1$;
\item[(2)] for every $j$ a triangulation of $[i_j,i_{j+1}]$ with $[w_\alpha,w_\beta,w_\gamma]<0$ for all its triangles $\alpha<\beta<\gamma$ (the \emph{pockets});
\item[(3)] a triangulation of $[0,k-1]$ with $[w_\alpha,w_\beta,w_\gamma]>0$ for all its triangles $\alpha<\beta<\gamma$ (the \emph{filling});
\item[(4)] a set $J\subseteq\{1,\dots,k-2\}$ with $[w_{j-1},w_j,w_{j+1}]>0$ for $j\in J$.
\end{enumerate}
Its \emph{cost} is $k-2-|J|$.

\begin{figure}[!ht]
\centering\figcert
\caption{A certificate. The path from $q$ to $t$ is drawn thick, the frame dashed. The $7$ triangles of the filling are blue, the $4$ triangles of the pockets gray. The $4$ circled vertices are the right turns of the path.}\label{fig:cert}
\end{figure}

\begin{lemma}\label{lem:cert}
If there is a certificate, then $w_0,w_1,\dots,w_{k-1}$ are, in this order, the vertices of a simple polygon $P$ with the side $tq$, and $\refl(P)$ is at most the cost.
\end{lemma}

\begin{proof}
\emph{The frame.} All points of $R\setminus\{q,t\}$ are on the left of $t\to q$. So the directions from $q$ to the other points of $R$ are in a half-open half-turn that ends with the direction to $t$. By (1) the directions from $q$ to $h_1,\dots,h_m$ turn counterclockwise, in total by less than $\pi$. Hence $h_0h_1\dots h_m$ is a simple polygon, star-shaped from $q$ and counterclockwise. Let $H$ be the closed region it bounds. With the other form of (1) the same holds with $t$ in place of $q$.

\emph{A disk.} Take a disk $F$ that is triangulated as in (3), with the boundary vertices $0,\dots,k-1$, and for every $j$ with $i_{j+1}>i_j+1$ a disk $K_j$ that is triangulated as in (2), and glue $K_j$ to $F$ along the boundary path $i_j,i_j+1,\dots,i_{j+1}$. The result is a disk $E$ made of triangles, with the boundary vertices $i_0,i_1,\dots,i_m$. (Two vertices of $E$ may be joined by more than one edge; this does not matter for the argument.) Orient $E$ so that the boundary of $F$ is traversed in the direction $0,1,\dots,k-1$. The triangles $\alpha<\beta<\gamma$ of $F$ are then positively oriented in this order, and those of the $K_j$ negatively, because the common path is traversed in the opposite direction from the other side. Let $f\colon E\to\R^2$ be the map that is affine on each triangle and sends the vertex $j$ to $w_j$. By (2) and (3), $f$ preserves the orientation on every triangle. It maps the boundary of $E$ bijectively onto the boundary of $H$.

\emph{$f$ is injective.} Let $z$ be a point that is not on the image of an edge. The number of points of $E$ over $z$, each counted with the sign of the orientation, is the winding number of $f|_{\partial E}$ around $z$. All signs are positive. So there is exactly one point over $z$ if $z$ is in the interior of $H$, and none if $z\notin H$. Next, $f$ maps every neighborhood of an interior point $u$ of $E$ onto a neighborhood of $f(u)$: this is clear inside a triangle and on an edge between two triangles, since they are mapped to different sides of the edge; at an interior vertex the triangles around $u$ are mapped with positive orientation and together wind around $f(u)$ at least once. Therefore two interior points $u\ne v$ with $f(u)=f(v)$ would give points $z$ with at least two points over them, and an interior point $u$ with $f(u)\in\partial H$ would give points $z\notin H$ with a point over them. On the boundary $f$ is injective. So $f$ is injective.

\emph{Conclusion.} The closed polygon $w_0w_1\dots w_{k-1}$ is the image of the boundary of $F$. So it is simple, and it is traversed counterclockwise around the region $f(F)$. Its vertices $q$ and $t$ are not reflex because $tq$ is a hull edge, and $w_j$ is not reflex for $j\in J$.
\end{proof}

\subsection{Satisfiability}
Each of the statements is split into \emph{cases}. A case fixes the number of points and the signs that are known: the signs of $R_{11}$ or $R_{14}$ (one of the vectors in $\mathcal H$ or $\mathcal B$), the signs that express the rotation order at $t$, and in (W) and (X) the word and the signs that follow from Lemma~\ref{lem:unseen} and \eqref{eq:signs} for the points of $T\cup\{p\}$. The signs of the other triples are Boolean variables.

A \emph{block} of a case is a choice of $\tau^*$, $R$, a certificate for a path through $R$ with cost at most $c(|R|)$ and, in (W) and (X), for each side of the path one of the conditions of Lemma~\ref{lem:sep}. If a single line $\ell$ serves all sides of the path, the programs of Section~\ref{sec:comp} require the position with respect to $\ell$ only for the vertices of the frame and for the points of $L$. This suffices: in the proof of Lemma~\ref{lem:cert} the polygon $P$ is contained in the region $H$ bounded by the frame, and a closed half-plane that contains the vertices of the frame contains $H$. All requirements of a block are of the form $\chi(a,b,c)=1$ for finitely many triples. Let $B_1,\dots,B_s$ be the sets of triples required by $s$ blocks. If the formula
\begin{equation}\label{eq:sat}
\bigwedge(\text{$\chi$ is admissible})\ \wedge\ \bigwedge_{i=1}^s\ \bigvee_{(a,b,c)\in B_i}\bigl(\chi(a,b,c)=-1\bigr)
\end{equation}
together with the fixed signs has no solution, then every admissible $\chi$ in this case satisfies all requirements of one of the blocks, and the statement holds in this case. In (E) the formula contains in addition one clause for each vector in $\mathcal B$ that extends the given vector in $\mathcal H$; it excludes this vector.

The blocks are found in a loop. A solver proposes a $\chi$ that satisfies the current formula; a search finds blocks whose requirements hold for $\chi$; their clauses are added. The loop ends when the formula has no solution. Table~\ref{tab:cases} shows the sizes.

\begin{table}[!ht]
\centering
\caption{The cases. ``Jobs'' counts the sign vectors of $R_{11}$ or $R_{14}$; for (W) and (X) the cases of one job are its words. The last column is the number of blocks, that is, of clauses of the second kind in~\eqref{eq:sat}.}\label{tab:cases}
\begin{tabular}{@{}llrrcrr@{}}
\toprule
statement & fixed & jobs & cases & length of words & $|T\cup\{p\}|$ or $|R_k|$ & blocks\\
\midrule
(E) & $R_{11}\in\mathcal H$ & 72 & 72 & --- & 14 & 28\,274\\
(F) & $R_{14}\in\mathcal B$ & 192 & 192 & --- & 16 & 4\,424\\
(W), $a=9$ & $R_{11}\in\mathcal H$ & 72 & 278 & 2--3 & 14--15 & 18\,853\\
(W), $a=10$ & $R_{11}\in\mathcal H$ & 72 & 252 & 2--4 & 15--17 & 53\,137\\
(W), $a=11$ & $R_{11}\in\mathcal H$ & 72 & 216 & 2--3 & 16--17 & 122\,613\\
(X), $a=12$ & $R_{14}\in\mathcal B$ & 192 & 576 & 2--3 & 17--18 & 18\,335\\
(X), $a=13$ & $R_{14}\in\mathcal B$ & 192 & 576 & 2--3 & 18--19 & 70\,561\\
\midrule
total & & 864 & 2\,162 & & & 316\,197\\
\bottomrule
\end{tabular}
\end{table}

\section{The computation and its checks}\label{sec:comp}

Theorem~\ref{thm:good} depends on the following computation, which exists in two forms. This section describes the first one, made of ordinary programs. The second one is the Lean proof of Section~\ref{sec:lean}. Its data were prepared from those of the first, but it does not rely on the first being correct.

\subsection*{The list \texorpdfstring{$\mathcal H$}{H}}
The list was computed twice. The first program branches on the signs of an $11$-point vector and closes a branch when a path with at most $3$ reflex vertices is certified. The second one uses Corollary~\ref{cor:cut}: if $\rho_{tq}(R_{11})\ge4$, then the cuts with $k=9$ and with $k=3$ both lead to a $9$-point set that needs $3$ reflex vertices. There are $4070$ sign vectors on $9$ points, with the hull edge fixed, for which no polygonization with fewer than $3$ is found. All their extensions by two points (about $6.7\cdot10^8$ candidates) were examined. Both programs give the same $72$ vectors.

\subsection*{The $2162$ cases}
For each case the blocks were written to a file. A checking program, which shares no code with the search, does the following. It reads the sign vector of $R_{11}$ or $R_{14}$ from the file and derives the other fixed signs from the definition of the case (the public version also compares this vector with the lists of $\mathcal H$ and $\mathcal B$); it checks for each block that the listed signs imply that it is a good block in the sense of Section~\ref{sec:exist}; it builds the formula~\eqref{eq:sat} from the definition of admissibility; it lets the solver \texttt{glucose4} prove that there is no solution; it checks the refutation with a separate small program for reverse unit propagation; and it keeps the clauses used in the refutation (the \emph{core}). All $2162$ formulas are refuted, and a second run with the public version gave the same numbers. The cores have $703\,223$ clauses together, of which $638\,798$ express admissibility on five labels and $64\,425$ come from blocks or from $\mathcal B$. The longest refutation has $386$ lines, and all of them together have $56\,619$ lines. The checks take about $5240$ seconds in total, and producing the blocks took about $3049$ seconds; at most $973$ MB of memory were used.

\subsection*{Further checks}
\begin{itemize}
\item A second checker was written separately, in C, from the definitions. It accepts all $316\,197$ blocks and closes all $2162$ cases by its own branching, without an external solver.
\item The $2162$ cores were given to the solvers \texttt{cadical153} and \texttt{minisat22}. Both find all of them unsatisfiable.
\item A separate program derived the list of cases anew from $\mathcal H$ and from the vectors excluded in (E). It agrees with the $864$ jobs, with nothing missing and nothing superfluous, and the sets of words are complete.
\item The argument of Section~\ref{sec:exist} was followed for $36\,000$ sets of points with integer coordinates, built around hard $11$-point sets. The $57\,710$ blocks that occurred were checked directly from the definitions of simplicity and of reflex vertices, without a failure. These sets meet only a part of the vectors in $\mathcal H$ and $\mathcal B$.
\item With blocks removed or with the wrong vector from $\mathcal H$, the same test fails, as it should; damaged blocks are rejected by the checkers.
\end{itemize}

\subsection*{Eight points}
For $\rhob(8)\le2$ there is one case: $8$ points with a fixed hull edge and no other fixed sign. The first computation uses $528$ blocks with cost at most $2$; the second checker accepts them and closes the case with $33$ branches.

\section{Fourteen and fifteen points}\label{sec:fourteen}

\begin{figure}[!ht]
\centering\figfourteen
\caption{A set with the same sign vector as the set $S_{14}$ in the proof of Theorem~\ref{thm:fourteen}, moved so that the points are easier to see, and a polygonization with the side $ab$ and $5$ reflex vertices.}\label{fig:fourteen}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:fourteen}]
\emph{Upper bound.} Corollary~\ref{cor:cut} with $k=8$ and Proposition~\ref{prop:small} give $\rhob(14)\le\rhob(8)+1+\rhob(7)\le2+1+2=5$ and $\rhob(15)\le\rhob(8)+1+\rhob(8)\le5$.

\emph{Lower bound.} Let $S_{14}$ be the set of the points
\begin{gather*}
a=(100,600),\quad b=(0,0),\quad (41,200),\ (44,113),\ (77,200),\ (80,129),\ (91,78),\\
(109,92),\ (120,60),\ (141,82),\ (152,35),\ (155,117),\ (182,17),\quad c=(200,0).
\end{gather*}
No three of them are on a line, and the convex hull is the triangle $abc$. All polygonizations of $S_{14}$ were enumerated by computer with integer arithmetic. Table~\ref{tab:fourteen} shows how many have a given number of reflex vertices. None of the $83\,177$ polygonizations with the side $ab$ has fewer than $5$.

For $15$ points let $S_{15}=S_{14}\cup\{(201,1)\}$. Again no three points are on a line and $ab$ is a hull edge. There are $196\,160$ polygonizations of $S_{15}$ with the side $ab$; of these $12\,346$, $79\,790$, $86\,703$, $16\,942$ and $379$ have $5$, $6$, $7$, $8$ and $9$ reflex vertices.
\end{proof}

\begin{table}[!ht]
\centering
\caption{The number of polygonizations of $S_{14}$, by the number of reflex vertices.}\label{tab:fourteen}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
reflex vertices & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
with the side $ab$ & 0 & 10\,836 & 43\,734 & 26\,851 & 1\,750 & 6\\
with the side $bc$ & 2\,379 & 26\,911 & 43\,641 & 12\,577 & 283 & 0\\
with the side $ca$ & 2\,027 & 32\,332 & 51\,655 & 15\,155 & 536 & 0\\
all & 3\,930 & 75\,451 & 173\,483 & 81\,476 & 6\,288 & 52\\
\bottomrule
\end{tabular}
\end{table}

The numbers for the side $ab$ were found with three programs that use different methods. The first decides for every pair of points whether it is a side; the second extends a path point by point; the third moves a line over the points from left to right and only adds up numbers, without listing polygons. The first and the third also give the other rows of Table~\ref{tab:fourteen}. Theorem~\ref{thm:fourteen} is not part of the formalization and is not used for Theorem~\ref{thm:main}. Since $\rho(S_{14})=4$, it says nothing about $\rho(14)$.

By Theorem~\ref{thm:fourteen} and the values in~\cite{AAK}, the method of~\cite{AAK} with a fixed $k\le15$ does not give a smaller factor than $5/12$. For $k=16$ it would need $\rhob(16)\le5$, which would give $2/5$ as well. We do not know whether this is true; our bound is $\rhob(16)\le6$.

\section{Formalization}\label{sec:lean}

Theorems~\ref{thm:main} and~\ref{thm:bar} are formalized in Lean~4 with Mathlib. The final statements are
\par\medskip
\noindent\begin{minipage}{\textwidth}
\begin{alltt}\small
theorem Reflex.Small.exists_polygonization \{S : Finset Pt\}
    (hG : GenPos S) (h3 : 3 \(\le\) S.card) :
    \(\exists\) v : Fin S.card \(\to\) Pt, IsPolygonization S v \(\land\)
      (reflexCount v : \(\R\)) \(\le\) (2 * S.card - 1) / 5

theorem Reflex.Small.rho_le \{n : \(\mathbb{N}\)\} (hn : 3 \(\le\) n) :
    (rho n : \(\R\)) \(\le\) (2 * n - 1) / 5

theorem Reflex.Small.rhoBar_le \{n : \(\mathbb{N}\)\} (hn : 2 \(\le\) n) :
    (rhoBar n : \(\R\)) \(\le\) (2 * n - 1) / 5
\end{alltt}
\end{minipage}
\par\medskip
\noindent They have no other hypotheses, and the finite statements of Section~\ref{sec:finite} are proved inside Lean, including (H) and $\rhob(8)\le2$.

\subsection*{What a reader has to check}
Lean checks the proofs. It does not check that the definitions agree with those of this paper; this has to be done by reading. All definitions in the three statements are in the file \texttt{Reflex/Defs.lean}:
\begin{itemize}
\item \texttt{Pt} is $\R\times\R$, and \texttt{turn a b c} is $[a,b,c]$.
\item \texttt{GenPos S}: no three distinct points of $S$ are collinear, with Mathlib's notion of collinearity.
\item \texttt{IsPolygonization S v}: the sequence $v$ has at least three terms, is injective and has the range $S$, and two different sides of the closed polygon have no point in common except for a common end.
\item \texttt{signedArea v}: the signed area of the closed polygon.
\item \texttt{reflexCount v}: the number of indices $i$ for which the product of \texttt{turn} at $v_i$ and \texttt{signedArea v} is negative. So the definition does not depend on the direction in which the polygon is traversed.
\item \texttt{rho n}: the supremum, over all sets $S$ of $n$ points in general position, of the minimum of \texttt{reflexCount} over the polygonizations of $S$. For $n\ge3$ the supremum is attained by a set $S$ (theorem \texttt{rho\_attained}).
\item \texttt{HullEdge p q S}: $p\ne q$ are points of $S$, and $[p,q,x]>0$ for all other $x\in S$.
\item \texttt{rhoEdge p q S}: the minimum of \texttt{reflexCount} over the polygonizations of $S$ with positive signed area in which $q$ follows $p$. For $|S|=2$ there is none, and the value is $0$.
\item \texttt{rhoBar n}: the supremum of \texttt{rhoEdge p q S} over all sets $S$ of $n$ points in general position and all $p,q$ with \texttt{HullEdge p q S}.
\end{itemize}
Lean gives the infimum of the empty set and the supremum of an unbounded set of natural numbers the value $0$. This plays no role for $n\ge3$: the required polygonizations exist and the values are bounded, which is also proved in Lean. The first theorem uses neither \texttt{rho} nor \texttt{rhoBar} and is the most direct statement.

\subsection*{How the proofs were checked}
The three theorems depend on no axioms other than the standard ones \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. In particular no result of a compiled program is trusted: the certificates are evaluated in the Lean kernel, which uses its built-in arithmetic for natural numbers. For this purpose the finite statements are decided by a small checker that is written in Lean and proved correct there. It represents clauses by integers, whose bits are the literals, and replays a refutation by reverse unit propagation, where each derived clause comes with the list of the clauses that are used.

The data for (E), (F), (W) and (X) are in $72$ files, one for each vector in $\mathcal H$. They contain $2162$ refutations with $54\,090$ uses of blocks and $92\,778$ derived clauses. The completeness of $\mathcal H$ is one refutation on $11$ points with $7384$ blocks, the $72$ exceptions and $9038$ derived clauses, cut into $42$ pieces. The data for $\rhob(8)\le2$ have $101$ blocks and $64$ derived clauses.

On January~4, 2027 the whole formalization was built from its source files without an error; only Mathlib was used in precompiled form. None of the $109$ files of the proof contains \texttt{sorry}, an added axiom or \texttt{native\_decide}. The build ran two processes at a time and took about $42$ minutes, not counting the time in which it was suspended; a single process used at most $4.9$~GiB of memory.

The compiled proofs were then checked again with three programs that come with Lean.
\begin{itemize}
\item \texttt{nanoda}, a kernel written in Rust by another author, accepted the proofs of the three theorems together with everything in Mathlib on which they depend.
\item \texttt{leanchecker} gives the declarations of a compiled file to the Lean kernel once more. It accepted $108$ of the $109$ files one by one; the file \texttt{Reflex.lean} was left out, because it only imports the others.
\item \texttt{lake comparator} confirmed that the three theorems have exactly the statements of a separate file, \texttt{Challenge.lean}, which contains no proofs, and that they use no other axioms; the Lean kernel accepted them again. We ran it on the project as already built and without its sandbox, which is not available on macOS. So this run guards against mistakes, not against manipulated files.
\end{itemize}
Finally we gave changed data to Lean. Three false claims were rejected: eight points with at most one reflex vertex, an instance with one exception missing from its list, and an instance without its blocks. In $40$ further tests, $20$ for each of two instances, one digit of the data was changed at a random place, and all of them were rejected.

\subsection*{Comparison with this paper}
Table~\ref{tab:lean} lists the corresponding statements. The formal proof follows the text, with these differences.
\begin{itemize}
\item \emph{Gluing.} In place of the regions in the proof of Lemma~\ref{lem:glue}, Lean works with paths and signed areas: a path from $q$ to $t$ is accepted if it is simple and if the polygon closed by $t\to q$ has positive signed area; the areas of the two parts and of the triangle $pqt$ add up.
\item \emph{The cut.} For Corollary~\ref{cor:cut} the text uses corners and the rotation order, as in~\cite{AAK}. Lean takes the cutting line from the ratio $[p,t,x]/[t,q,x]$, following~\cite{LHcomment}. Both give the same blocks.
\item \emph{Certificates.} Lemma~\ref{lem:cert} is proved here by gluing triangles to a disk. Lean counts, with signs, how often a ray in the direction away from $q$ (or $t$) crosses the sides of the triangles.
\item \emph{Separating lines.} The programs of Section~\ref{sec:comp} treat blocks with a single cutting line and blocks that consist of all seen points separately. Lean has one form of certificate, with a line for each side of the path, as in Lemma~\ref{lem:sep}.
\item \emph{Data.} The blocks and refutations in Lean were made from those of Section~\ref{sec:comp}, but they are not the same: many blocks were converted or split, and the refutations were generated anew. For (H) the programs use exhaustive enumeration and Lean uses one refutation.
\end{itemize}

\begin{table}[!ht]
\centering\footnotesize
\caption{Statements of this paper and the theorems of the formalization that take their place. The namespace \texttt{Reflex} is omitted.}\label{tab:lean}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\toprule
this paper & Lean & file\\
\midrule
Lemma~\ref{lem:glue} & \lean{glue} & \lean{Reflex/Path}\\
Lemma~\ref{lem:straight} & \lean{cheapBlock_of_rotation} & \lean{Reflex/Sweep}\\
Corollary~\ref{cor:cut} & \lean{split}, \lean{rhoBar_step}, \lean{rhoBar_le_half} & \lean{Reflex/Split}, \lean{Reflex/Main}\\
Proposition~\ref{prop:small} & \lean{rhoBar_eight_le}, \lean{small_eight} & \lean{Const/Eight_data}, \lean{Const/Base}\\
Theorem~\ref{thm:good} & \lean{Small.everyLargeSet_twenty} & \lean{Reflex/MainTheorem}\\
Theorem~\ref{thm:bar} from Theorem~\ref{thm:good} & \lean{rhoBar_le_of_cheapBlocks} & \lean{Const/Base}\\
Theorem~\ref{thm:bar} & \lean{Small.rhoBar_le} & \lean{Reflex/MainTheorem}\\
the sweep, Lemma~\ref{lem:unseen} & \lean{exists_start}, \lean{exists_next}, \lean{exists_run} & \lean{Reflex/Sweep}\\
Lemma~\ref{lem:sep} & \lean{cheapBlock_of_safeBlock}, \lean{SafeCert.safeBlock} & \lean{Reflex/Sweep}, \lean{Reflex/CertSafe}\\
reduction to the finite statements & \lean{everyLargeSet_of_checks}\texttt{\textquotesingle} & \lean{Const/Base}\\
admissible sign vectors & \lean{SignAx}, \lean{signAx_signOf} & \lean{Reflex/Final}\\
Lemma~\ref{lem:cert} & \lean{isArc_of_certificate}, \lean{ArcCert.isArc} & \lean{Reflex/Fill}, \lean{Reflex/Cert}\\
(H) & \lean{Chk.t72} & \lean{Cov/T72_all}\\
(E), (F), (W), (X) & \lean{Chk.signI}, \lean{Chk.signII4} & \lean{Const/All4}\\
Theorem~\ref{thm:main} & \lean{Small.exists_polygonization}, \lean{Small.rho_le} & \lean{Reflex/MainTheorem}\\
\bottomrule
\end{tabular}
\end{table}

\section{Remarks}

\emph{The constant.} The number $2/5$ comes from the function $c(k)$ in~\eqref{eq:c}, which is chosen so that a block of $k$ points pays for itself at the rate $2/5$. We have not proved a finite statement of this kind for a smaller rate. The additive term depends on small cases. If $\rhob(13)=4$ is taken from~\cite{AAK}, then among the bounds for $m\le19$ equality with $(2m-1)/5$ remains only for $m=18$. So a proof of $\rhob(18)\le6$ would give $\rhob(n)\le(2n-2)/5$ for all $n\ge2$ by the argument of Section~\ref{sec:induction}.

\emph{Three points on a line.} The sign vectors have no zeros, and the limit of polygonizations of nearby sets in general position need not be simple. So we do not know whether the bound of Theorem~\ref{thm:main} holds without the condition.

\emph{The gap.} We have no new information on lower bounds. We have no evidence that the factor $2/5$ is best possible.

\subsection*{Acknowledgments}
This work was carried out with the AI system Claude (Anthropic), which produced the construction, the proofs, the computations, the Lean code and most of the text. The author takes full responsibility for the content. The author thanks the contributors of the group lean4human; the comment~\cite{LHcomment} in their public discussion gave the idea for the cut used here.

\subsection*{Software declaration}
The programs of Section~\ref{sec:comp} are written in Python~3 and C for this work; the solvers \texttt{cadical195}, \texttt{cadical153}, \texttt{glucose4} and \texttt{minisat22} are used through the package PySAT. The formalization is written for Lean~4 (version 4.37.0-rc1) and Mathlib (tag \texttt{v4.37.0-rc1}). The repository \codeurl{} contains the Lean code, the blocks of the $2162$ cases with the programs that produce and check them, the programs that write the data for Lean, and the three programs of Section~\ref{sec:fourteen}. The exhaustive searches for $\mathcal H$, the search for the blocks on $8$ points, and the programs of the further checks in Section~\ref{sec:comp} are not included; the proof in Lean does not depend on them.

\end{document}